\documentclass[10pt,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=26mm,headheight=14pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array,graphicx,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{microtype}
\definecolor{Blue}{HTML}{245488}
\definecolor{Teal}{HTML}{00766D}
\definecolor{Ochre}{HTML}{B54A27}
\definecolor{Ink}{HTML}{26394D}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\DeclareMathOperator{\Lam}{Lam}
\newcommand{\credit}{\author{Eren Ercan}\email{eren321@gmail.com}\date{27 December 2026}}
\newcommand{\opening}{\maketitle\tableofcontents\medskip}
\newenvironment{results}{\par\begingroup\small\noindent\begin{tabular*}{\linewidth}{@{}p{.225\linewidth}@{\extracolsep{\fill}}p{.65\linewidth}r@{}}\toprule Setting & Conclusion & Result\\\midrule}{\bottomrule\end{tabular*}\par\endgroup\medskip}
\tikzset{>=Latex,every node/.style={font=\small},dot/.style={circle,fill=Ink,inner sep=1.9pt}}

\title[Total reality in the Minkowski plane]{Every Laman graph is totally real in the Minkowski plane}
\hypersetup{pdftitle={Every Laman graph is totally real in the Minkowski plane}}
\credit
\hypersetup{pdftitle={Every Laman graph is totally real in the Minkowski plane},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
For every Laman graph and every choice of spacelike and timelike bars there are open sets of intervals on which the whole complex fibre is simple and real. We give a finite separation bound along generic real weight directions. The result extends to the coordinatewise product of any two real linear spaces of complementary projective dimensions. Over every algebraically closed field, including characteristic two, the generic fibre count is the flip product of the two matroids. We describe the strata when some intervals vanish, classify closed chains of all nonzero causal types and give integer examples with up to $136$ realisations.
\end{abstract}
\opening
\begin{results}
Laman graphs & All signs, all generic real weights, no further complex points & \ref{main}\\
Linear spaces & Flip product in every characteristic and total reality & \ref{flip}\\
Geometry & A finite bound for separation and recovery of both trees & \ref{effective}\\
Rigid graphs & Relative open sets with the full real count & \ref{rigid}\\
Null bars & Dimensions, finite counts and real strata & \ref{zeros}\\
Sign assignments & Universal reality and infinitesimal rigidity & \ref{signs}\\
Closed chains & Topology for pure and mixed signs, including equal sums & \ref{chains}\\
\end{results}

\section{Intervals and the two null coordinates}
In the plane with form $u^2-v^2$ take $x=u+v$ and $y=u-v$. For each edge $e=ij$ of a connected graph put $X_e=x_j-x_i$ and $Y_e=y_j-y_i$. A placement with intervals $a_e$ satisfies
\begin{equation}\label{interval}
                           X_eY_e=a_e .
\end{equation}
We take translations and $(x,y)\mapsto(\sigma x,\sigma^{-1}y)$ as equivalences, with $\sigma\ne0$ in the field in question. Over $\R$ these include boosts and central inversion. Over $\C$ this is the direct complex Euclidean convention in null coordinates. We count labelled placements. A nonzero interval fixes a unique representative by placing its tail at zero and taking $X_e=1$. A solution is real if that representative is real.

A Laman graph has $n\ge2$ vertices, $m=2n-3$ edges and at most $2k-3$ edges on any $k\ge2$ vertices. Its generic complex count is denoted by $\Lam(G)$ \cite{Cap}. For $n\ge3$ this is twice the count modulo all complex isometries. A real orbit in our slice splits into two if only positive boosts and translations are allowed.
\newpage\begin{theorem}\label{main}
For each Laman graph there is a finite union $\mathcal H$ of proper rational linear subspaces of $\R^E$ such that for every $w\notin\mathcal H$ and every $c\in(\R^*)^E$, all sufficiently small $t>0$ give
\[
             a_e=c_e t^{w_e}
       \quad\Longrightarrow\quad
       \#\{\text{complex realisations}\}=\Lam(G).
\]
Every point is real and simple. Each orthant contains a nonempty open set of such data. The same count and simplicity hold with complex nonzero $c$.
\end{theorem}
The signs prescribe whether each bar is spacelike or timelike. The Euclidean real form imposes $Y=\bar X$ and has a different real count. For instance the eight-vertex graph in Section~\ref{examples} attains $90$ here and cannot attain $90$ for generic Euclidean lengths.

The two factors in \eqref{interval} belong to the same linear space of differences. Their leading terms will be independent variables up to signed repetitions. An edge links one variable in each factor. When these links form a tree, propagation gives a unique real answer for every sign choice.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.96cm,y=.91cm]
\begin{scope}
\draw[->,gray](-.4,0)--(4.5,0)node[right]{$x$};
\draw[->,gray](0,-.2)--(0,3.6)node[above]{$y$};
\coordinate(A) at (.4,.4);\coordinate(B) at (1,3);\coordinate(C) at (4,.93);
\draw[very thick,Blue](A)--(B)node[midway,left]{$12$};
\draw[very thick,Teal](A)--(C)node[midway,below]{$13$};
\draw[very thick,Ochre](B)--(C)node[midway,above right]{$23$};
\foreach \pt/\lab/\dir in {A/1/left,B/2/above,C/3/right}{\node[dot,label=\dir:$\lab$]at(\pt){};}
\node at (2.1,-.73){$x=(0,u,U),\quad y=(0,V,v)$};
\end{scope}
\begin{scope}[shift={(6,.45)}]
\node at (1.5,3.10){$|u|\ll |U|,\quad |v|\ll |V|$};
\node[dot,label=left:$u$](u) at (0,2){};
\node[dot,label=right:$V$](V) at (3,2){};
\node[dot,label=left:$U$](U) at (0,0){};
\node[dot,label=right:$v$](v) at (3,0){};
\draw[very thick,Blue](u)--node[above]{$a_{12}$}(V);
\draw[very thick,Ochre](V)--node[below right]{$-a_{23}$}(U);
\draw[very thick,Teal](U)--node[below]{$a_{13}$}(v);
\node at (1.5,-1.18){$a_{23}=(U-u)(v-V)$};
\end{scope}
\begin{scope}[shift={(12.67,1.65)}]
\node[align=left] at (0,0){$U=1$\\[5pt]$V_0=-a_{23}$\\[5pt]$u_0=a_{12}/V_0$\\[5pt]$v_0=a_{13}$};
\end{scope}
\end{tikzpicture}
\caption{One of the two lifts of a triangle with $|a_{23}|$ largest. In null coordinates the small differences occur on different edges. Keeping the largest term of each difference gives the tree in the middle. The four entries at right solve its three equations in the indicated gauge.}
\label{triangle}
\end{figure}

Capco et al. developed the valuation recursion for bigraphs \cite{Cap}. Clarke et al. computed the tropical intersection for the planar count \cite{Rig} and subsequently identified the generic complex degree for two linear spaces with the flip product \cite{Flip}. Our lifting argument uses a gauge with one fixed coordinate. It works over the residue field itself and answers the characteristic question of \cite[Remark 1.5]{Flip}. Gortler and Thurston compare generic global rigidity across signatures \cite{GT}. Kourganoff proves universality results for Minkowski linkages \cite{K}. Here we seek simultaneous reality throughout a finite fibre.

\section{A product of linear spaces}
For nonempty $E$, $|E|=m$, let $U,V\subset k^E$ have ranks $r,s$. On their parts with no zero coordinates consider
\[
              (X,Y)\longmapsto (X_eY_e)_{e\in E}
        \quad\text{modulo } (X,Y)\sim(\sigma X,\sigma^{-1}Y).
\]
The matroid of $U$ records independence of the coordinate forms restricted to $U$. A flat is a set containing all forms in its span. A loop is a zero form. We exclude loops unless stated, since one makes a nonzero target impossible.

\subsection*{Flags and a forest}
Take a chain of flats $\varnothing=F_0\subsetneq F_1\subsetneq\cdots\subsetneq F_l=E$. On its blocks $F_i\setminus F_{i-1}$ assign heights $h_1>\cdots>h_l$. All such vectors constitute the affine Bergman fan in the minimum convention. Indeed in a valued extension trivial on $k$, the sets of coordinates of valuation at least a given threshold are flats by linear dependence. Conversely choose an adapted basis of forms successively spanning each flat. Giving these basis coordinates the indicated powers of a parameter with generic nonzero leading coefficients realises the prescribed rational heights. The same fan over $\R$ is obtained by taking closures. Full flags have $l=r$ and increase rank by one at each step.

For two flags join their blocks by one edge per coordinate. Denote the resulting bipartite multigraph by $H$ and the map from block heights to edge sums by $A_H$. Changing the sign on the second part turns the map into an incidence matrix. Thus full row rank is equivalent to $H$ being a forest. In the square case $r+s=m+1$ it forces full flags and a tree. The image lattice is then saturated, since deleting a root column gives determinant $\pm1$ by leaf removal.

The flip product of the matroids is the stable intersection number of their projective Bergman fans after negating the second \cite{Flip}. We recall the conventions to make the count explicit. Empty intersection gives zero, and a nonempty stable intersection of positive dimension gives infinity. Nonemptiness is equivalent to a pair of maximal cones whose spans sum to the whole space \cite[Lemma 2.4]{Flip}, hence to a forest as above. For $r+s=m+1$, translating the second fan by a generic weight $w$ counts the pairs of flags with $A_H(h,h')=w$ and strict heights. Each contributes one. Indeed the full flag cones have weight one, their integral spans consist of the block-constant integer vectors modulo constants, and the lattice index is the tree determinant. This is the displacement rule for stable intersection \cite{MS}.

\begin{theorem}\label{flip}
Over every algebraically closed field the generic cardinality modulo scaling is the flip product. Whenever the map is dominant its differential has full row rank at a general point. In the square case the entire generic fibre splits into simple series over the coefficient field along a generic integral weight. For two real spaces in the square case every orthant contains an open set over which the full complex fibre consists of simple real points, with the count predicted by the flip product.
\end{theorem}
\begin{proof}
If the map is dominant, take a rational $w$ outside the finitely many deficient images $\operatorname{im}A_H$. The target $c_e t^{w_e}$ for algebraically independent units $c_e$ is generic over $k$. In an algebraic closure of the Laurent series field with these constants and cleared denominators, any solution gives two flags by taking valuations. The block graph has full row rank. Refining flags preserves this rank. Conversely, given full flags forming a forest, choose strictly decreasing integral heights on each side, and assign the basis coordinates these powers of $t$. Each coordinate form on block $i$ has an expansion
\begin{equation}\label{adapted}
             X_e=b_e d_i+\sum_{j<i} b_{ej}d_j,\qquad b_e\ne0,
\end{equation}
where $d_i$ is the chosen basis coordinate of block $i$. After scaling rows and columns by the corresponding powers and leading coefficients, the logarithmic differential reduces to the incidence matrix. It has a maximal minor $\pm1$. The differential therefore has full row rank in every characteristic. This proves dominance, and the dimension of a generic fibre after scaling is $r+s-1-m$.

In the square case fix a root block on the first side and shift heights so its height is zero. Set $d_i=t^{h_i}\lambda_i$ and $d'_j=t^{h'_j}\mu_j$ with root unit one. Divide each equation by $t^{w_e}$. By \eqref{adapted} all remaining correction terms contain strictly positive powers of $t$. At zero one has
\begin{equation}\label{units}
                b_e b'_e\lambda_{i(e)}\mu_{j(e)}=c_e .
\end{equation}
Tree propagation gives one solution over the field of the data, with invertible Jacobian. For integral $w$ all heights are integral by the determinant. Successive coefficient comparison solves for the units in $k[[t]]$ when $k$ contains the constants, even with arbitrary prescribed target units in place of the $c_e$. This also proves uniqueness in any valued algebraic extension with those residues. Subtract two solutions and factor the difference by a matrix reducing to the invertible Jacobian.

Conversely the valuations of any solution give full flags. Their basis coordinates have just the required valuations. After root normalisation their residues have to solve \eqref{units}. This exhausts the geometric fibre over the valued field. Taking algebraically independent constants computes the generic degree and gives the flip count. The count is constant for real $w$ off the deficient images by rational density, since a change of a strict inequality would merge two consecutive blocks and give a deficient image.

For a real or complex archimedean lift, replace each positive power in the correction terms by a separate small variable. The analytic implicit function theorem gives simple convergent branches, real for real constants. Distinct flags have distinct valuations modulo the common shift, so the corresponding coordinate ratios separate them for all sufficiently small $t>0$. Lemma~\ref{saturation} below rules out any other point, including at irrational weights.
\end{proof}

\begin{lemma}\label{saturation}
Let a dominant morphism of smooth irreducible complex varieties of the same dimension have generic degree $D$. If a fibre contains $D$ distinct points with invertible differential, it consists of these points alone.
\end{lemma}
\begin{proof}
Take disjoint inverse neighbourhoods of the $D$ points over a common neighbourhood of the target. Any additional point has a neighbourhood disjoint from smaller such neighbourhoods. Within it there are points mapping into the generic degree locus, since its preimage is a dense Zariski open set. Sufficiently close to the extra point these give a $(D+1)$st preimage, a contradiction.
\end{proof}
For a nondominant map the valued argument excludes any point along generic rational weights. More directly, at real weights choose the exceptional set also to include ties of monomials of a nonzero polynomial vanishing on the image. The leading monomial excludes a solution for small $t$. This covers the zero count in Theorem~\ref{flip}.

\begin{corollary}\label{affine}
The total reality conclusion holds for square products of real affine spaces $U_0,V_0$ of dimensions adding to $m$, in particular for pinned planar systems with independent coordinates in the two null directions and a generically finite dominant interval map.
\end{corollary}
\begin{proof}
Homogenise both spaces by adjoining a coordinate each, and prescribe product one in the new slot. Scaling makes both homogenising coordinates one. Weights can be translated by a constant to make the new weight zero, since all deficient images contain the constant vector. A common rescaling of targets adjusts the last coefficient to one.
\end{proof}

\section{Merge trees and a finite separation bound}
\label{trees}
For a connected graph, let the two spaces be its cut space, the space of edge differences. The superlevel flats are the internal edges of connected components, since a difference telescopes along a path. Record all nonsingleton components in one hierarchy, giving a cluster the largest threshold at which it occurs. Heights increase from parent to child. The height of an edge is that of the smallest cluster containing its two ends. The components recover the hierarchy uniquely. Conversely any rooted hierarchy of connected vertex sets with singleton leaves and strictly increasing heights on descent gives such flats. Disjoint clusters may tie.

Each hierarchy has at most $n-1$ internal nodes, with equality for a binary tree. Join the nodes of two hierarchies by the edges of $G$ as above. Now define $\mathcal H$ in Theorem~\ref{main} using just the deficient images of these hierarchy maps. For $w$ outside them every solution in heights gives two binary trees and a tree $H$. Call such a pair admissible when its parent inequalities hold. Allowing disjoint ties keeps the original range of weights.

To write the lift, choose one child at each internal node $S$ and give it offset $d_S$, giving the other child zero. Sum these contributions along the path to each leaf. For every pair $i,j$ the difference is
\begin{equation}\label{offset}
 x_j-x_i=\pm d_S+\sum_{T\subsetneq S}P_{ij,T}d_T,
 \qquad P_{ij,T}\in\{0,1,-1\},
\end{equation}
where $S$ is the first common ancestor. The offsets give coordinates modulo translation, since each cluster has a graph edge joining its children and we can solve upwards.
\begin{proof}[Proof of Theorem~\ref{main}]
The generic complex degree is $\Lam(G)$ by planar rigidity and the invertible complex change of coordinates. For rational weights the valuation proof of Theorem~\ref{flip} works with \eqref{offset}. In a valued solution each offset has the indicated valuation by upward induction using a crossing edge. Every parent equality contracts a node, so the number of admissible pairs is locally constant off $\mathcal H$. Rational density gives $\Lam(G)$ pairs for all the asserted weights. With $d_S=t^{h_S}(\lambda_S+o(1))$, the leading coefficients are determined by \eqref{units} with $b_e,b'_e=\pm1$. Formula \eqref{offset} gives these asymptotics for all pairs of vertices. Different trees differ in their pair heights modulo a constant. The analytic lifts and Lemma~\ref{saturation} finish the proof. Real inverse neighbourhoods give openness.
\end{proof}

In a frame with $|X_f|=|Y_f|$ the absolute slope $|Y_e/X_e|$ is a positive constant times $t^{s_e-s_f}(1+o(1))$, where $s_e=w_e-2h_{S(e)}$. For $e\ne f$ the slope exponents are distinct outside further hyperplanes. Indeed the height difference is an integral linear form by propagation along $H$, and the coefficient of $w_e$ in $s_e-s_f$ is odd. In this frame every other edge tends projectively to a null direction. A bar may shrink or diverge. A nonzero interval still gives two nonzero null differences.

\begin{theorem}\label{effective}
Take $w=-\log|a|\notin\mathcal H$ componentwise, using natural logarithms. Suppose every parent to internal child gap in every admissible pair is at least $\log(100m^2)$. Every complex solution is simple and real for real $a$. Its two trees can be read by single linkage in the two null coordinates. This recovery remains valid if every pairwise distance in each coordinate is multiplied independently by a factor in $[1/2,2]$.
\end{theorem}
\begin{proof}
Propagate the signed leading offsets on $H$ with the given products $a_e$ and one offset fixed at one. Their moduli are $e^{-h_S}$. Write each offset as its leading value times $e^{z_S}$. On $\|z\|_\infty\le1/8$ the ratio of the error in \eqref{offset} to its first term has modulus at most $B=me^{1/4}/(100m^2)$ and derivative row sum at most $2B$. This holds also for nonedges. For the equations the logarithmic correction $L$ sums two terms $\log(1+\text{error ratio})$ per row. Hence
\[
      \|L\|_\infty\le 2B/(1-B),\qquad
      \|DL\|_\infty\le 4B/(1-B).
\]
The inverse of the rooted incidence matrix has row sums in absolute value at most $m$. Thus $z\mapsto-A_H^{-1}L(z)$ takes the ball into itself and is a contraction. This gives a simple lift per pair. Distances across a cluster are within factors $e^{\pm1/8}(1\pm B)$ of its leading modulus. Even with the stated errors all distances within either child are smaller than every cross distance. Consequently single linkage joins each child before it crosses to its sibling. This proves distinctness and Lemma~\ref{saturation} applies.
\end{proof}
For instance take $a_j=\pm(100m^2)^{2^j}$ with edges numbered from zero. A deficient block graph has a cycle, giving a forbidden alternating sum of distinct powers of two. Heights along a tree differ within each part by nonzero signed sums of distinct powers times $\log(100m^2)$. Thus these integers work simultaneously for all signs.

\begin{corollary}\label{rigid}
For any generically rigid plane graph, fix a spanning Laman graph and prescribe signs on its edges. The complex measurement variety has a relatively open set of smooth real data with those signs on which the whole generic count is attained by simple real placements.
\end{corollary}
\begin{proof}
Choose an open set from Theorem~\ref{main} for the basis. All additional measurements are functions on the finitely many real inverse branches. The projection of the measurement variety to the basis is dominant and generically finite. Avoid the projection of the exceptional lower dimensional locus where the full map fails to have its generic simple count, a coordinate vanishes, or the variety is singular. This is possible since the closure of that projection is proper. Every extension on the resulting real sheets has only real inverse points, as each restricts to a basis solution.
\end{proof}
Additional signs can be constrained. For example, without any zero differences, a positive pair has the same order in $x$ and $y$. This is an order constraint on a complete graph.

\section{Vanishing intervals}
Let $G$ be Laman. Give a set $Z$ of bars interval zero and put $D=E\setminus Z\ne\varnothing$. At a placement write $S=\{e:X_e=0\}$ and $T=\{e:Y_e=0\}$. They are flats with $S\cup T=Z$. Both may contain a collapsed bar. Write $r(S)$ for the graphic rank. Contract $S$ in the first factor, $T$ in the second and restrict their cut spaces to $D$. The test below uses those two restricted spaces, including possible loops.
\begin{theorem}\label{zeros}
For generic nonzero data on $D$ the stratum with these zero sets occurs if and only if the two restricted spaces admit a pair of full flags with forest block graph and have no loops. Its dimension modulo translations and scaling is
\[
                         |Z|-r(S)-r(T).
\]
When this is zero its cardinality is the flip product of the restricted matroids. There are open sets in every orthant of the remaining intervals where all finite strata are entirely real and each occurring positive-dimensional stratum has a smooth real point of its stated dimension. If all occurring strata have dimension zero this counts the whole fibre by a sum over the zero sets.
\end{theorem}
\begin{proof}
Before restriction to $D$ the two linear spaces have dimensions $n-1-r(S)$ and $n-1-r(T)$. Requiring no further zeros removes proper hyperplanes by flatness. Dominance is unchanged by this removal. Theorem~\ref{flip} and the fibre dimension formula give the test and dimension. Any kernel of restriction contributes a free affine direction, so in dimension zero there is no kernel. A removed hyperplane then has nondense image. Generic smoothness applies to each stratum. It is the reduced stratum whose points we count. A double zero in \eqref{interval} can make the full equations singular.

Choose one generic rational weight on $D$ for all these finitely many problems. For a dominant rectangular problem a generic valued solution gives flags. A level containing several rank steps can be refined. We give the detail ensuring strict heights. In the coarse flags the height map has full row rank by genericity of the weight. Introduce small strictly ordered offsets inside each split block. Cancel their edge sums by shifts constant on the old blocks using a right inverse of the old map. Small shifts preserve all old strict inequalities. The refined graph is a forest. Fix one unit per component and propagate \eqref{units}. The implicit function theorem now gives a real point with surjective differential on the restricted spaces. Lift it by real linear sections before restriction. Any forbidden hyperplane containing the kernel descends to a proper hyperplane in the restricted space. A small generic perturbation of the real point avoids these since the map is a submersion, and the other hyperplanes are avoided in the kernel directions. More precisely, each submersion maps its dense open complement of forbidden hyperplanes onto an open dense subset of a common target neighbourhood. Intersect these finitely many subsets and the genericity conditions. For square problems use Theorem~\ref{flip} and Lemma~\ref{saturation}.
\end{proof}
If $D$ is empty the unquotiented locus is simply the union of the linear spaces $X|_S=Y|_T=0$ over covers of $E$. This includes common zero configurations where a nonzero-edge gauge is unavailable.

\section{Triangles, successive attachments and closed chains}
Adding a vertex at differences $(\xi,\eta)$ from the first parent gives $\xi\eta=a$ and $(\xi-X)(\eta-Y)=b$, where $(X,Y)$ separates the parents. Thus
\[
          Y\xi^2-(a+XY-b)\xi+aX=0,\qquad
          \Delta=(XY-a-b)^2-4ab .
\]
For opposite signs $\Delta>0$. A non-null pair gives two simple real children. For a nonzero null separation one root survives, as the linear equation or its counterpart in $\eta$ shows. Coincident parents give no child. Induction proves that with opposite signs at every addition all finite complex solutions are real for all magnitudes. Generically the number is $2^{n-2}$. For a triangle with positive intervals, $\Delta>0$ means one square root exceeds the other two combined. At equality the two points coalesce. The Euclidean form is feasible for $\Delta\le0$.

\subsection*{When every magnitude gives reality}
There is a first-order criterion for the universal quantifier over magnitudes. Let $U$ be the real cut space and prescribe signs $s_e$. A singular placement below means that the interval differential has a kernel beyond translations and scaling.
\begin{proposition}\label{signs}
For a Laman graph the following conditions are equivalent.
\begin{enumerate}
\item Every finite complex solution of every nonzero interval vector of signs $s$ is real modulo our equivalence.
\item No real placement with these signs is singular.
\item For each real diagonal $D$ of signs $s$, if $U\cap D^{-1}U$ contains a vector with no zero entry, its dimension is one.
\end{enumerate}
\end{proposition}
\begin{proof}
Write a complex solution as $(X+iP,Y+iQ)$ with real cut vectors. Rotate the first factor by a common unit scalar and the other by its inverse so that no $X_e$ vanishes. The imaginary equation gives $Q_e=-Y_eP_e/X_e$, whence
\[
          a_e=X_eY_e\big(1+(P_e/X_e)^2\big).
\]
Thus $(X,Y)$ has the same signs, and $(P,Q)$ is an infinitesimal motion. It is a scaling precisely when $P$ is proportional to $X$, which is equivalent to reality in the quotient. Conversely any extra motion gives the nonreal placement $(X+i\epsilon P,Y+i\epsilon Q)$ with the prescribed signs for $\epsilon\ne0$. Finally at a real placement set $D_{ee}=Y_e/X_e$. The possible $P$ are precisely $U\cap D^{-1}U$, and conversely any nowhere-zero $X$ there gives the placement $(X,DX)$.
\end{proof}
In particular an assignment with universal reality has only simple finite solutions, even at magnitudes where the count drops. Conversely the criterion detects nonreal solutions that may occur on exceptional fibres. For example, add two children to parents $(0,0),(1,1)$ at $(2,-1),(2,-2)$, then use the two children as parents with new intervals $1,-1$. The first two steps have opposite signs on their added bars. On the indicated branch the new parents have a null separation and only one child survives. All branches remain real.

Strict reversed triangle inequalities on both faces of a prism do not suffice for total reality. Put the first triangle at $x=(0,1,3)$, $y=(0,1,2)$ and take the second at
\[
            x'=4+\mathrm i(1,2,3),\qquad y'=4-\mathrm i(1,2,6),
\]
where the translations are componentwise. The two interval triples are $(1,2,6)$ and $(1,4,10)$ and the matching intervals are $(17,13,20)$. This solution is nonreal with the first edge fixed. For $X=x'-x$, $Y=y'-y$ and $s=(1,2,3),t=(1,2,6)$ the derivative of the matching intervals in the two translations and logarithmic boost about $(4,4)$ has rows
\[
                   (Y_j,X_j,\mathrm i(s_jY_j+t_jX_j)).
\]
Its determinant is $108+12\mathrm i$. Both triangular frameworks are simple modulo direct motion, hence this nonreal solution persists on an open set.

\subsection*{Closed chains}
\begin{theorem}\label{chains}
For an oriented closed chain of $n\ge3$ labelled sides of nonzero intervals, take the same quotient as in \eqref{interval}. If both signs occur, the space is the disjoint union of $2^{n-1}-2$ copies of $\R^{n-3}$. For one sign put $l_i=\sqrt{|a_i|}$. For each unordered bipartition into nonempty $P,N$ let $l(P)\ge l(N)$, using sums. Its contribution for strict inequality is
\[
       \R^{|P|-1}\times S^{|N|-2}\quad (|N|\ge2),
\]
and empty for $|N|=1$. At equality the piece is the cone with radial coordinate $[0,\infty)$ on $S^{|P|-2}\times S^{|N|-2}$ if both sizes exceed one, and a point otherwise.
\end{theorem}
\begin{proof}
Let $P,N$ be the positive and negative $X_i$, up to simultaneous reversal. Normalise $\sum_P X_i=1$. Closure reduces on two open simplices to
\[
      f_P(u)=f_N(u),\qquad f_I(u)=\sum_{i\in I}a_i/u_i,\qquad u_i=|X_i|.
\]
For mixed signs in one group split its simplex by the total positive share $b$. Keeping the two conditional proportions fixed, its value is $A/b-B/(1-b)$ with $A,B>0$, a diffeomorphism onto $\R$. Elimination leaves a product of open simplices of total dimension $n-3$. Only the partition separating the signs is impossible.

For pure signs change the overall sign if necessary. Each function has minimum $l(I)^2$ at $u_i=l_i/l(I)$, and increases strictly to infinity on every ray from that point, by strict convexity. Use the direction and the square root of the excess as polar coordinates. This gives a homeomorphism with $\R^{|I|-1}$, including the one-point simplex. The equation is a difference of squared radii equal to the difference of the minima. This proves every case.
\end{proof}
For strict unequal sums the compact part occurs precisely when one side exceeds the sum of all others, equivalently when the Euclidean polygon space is empty. It is $S^{n-3}$, two separate points for a triangle. Equality of a single side with the remaining sum gives a compact point. For four-bar position analysis see Heged\H us and Moore \cite{HM}.

\section{Integer examples and the real forms}\label{examples}
The $608$ unlabelled Laman graphs on eight vertices have the following pinned counts.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrrrr@{}}\toprule
$\Lam(G)$&64&88&90&96&104&108&112&120&128&136\\
Graphs&525&12&1&49&2&1&15&1&1&1\\\bottomrule
\end{tabular}
\end{center}
One can generate the list by both Henneberg moves, discarding isomorphic copies. Removing a degree-two vertex halves the count. This leaves $32$ eight-vertex graphs and the smaller cases for the recursion in \cite[Theorem 1.4]{Flip}. The table gives the maximum simple real count over magnitudes for each graph in every prescribed orthant by Theorem~\ref{main} and persistence of simple points.

The following edge orders use vertices numbered from zero. The counts are pinned. The first two rows give the prism and $K_{3,3}$.
\begin{center}\small
\begin{tabular}{@{}rl@{}}\toprule
Count & Edges and intervals in that order\\\midrule
24 & $01,12,02,34,45,35,03,14,25$\\
& $30,3,3,18,1,4,3,2,14$\\
16 & $03,04,05,13,14,15,23,24,25$\\
& $186,34,62,4,15,1,6,3,1106$\\
56 & $01,02,03,04,13,16,24,26,35,45,56$\\
& $100,443,155,140,751241,23576,194873,665616,6058,284003,2965$\\
136 & $04,05,06,07,12,13,14,15,25,26,36,37,47$\\
& $19320356,6564,2246876826179,37925,251801070,453428994538,129626,$\\
& $100,20896465795,289752,1883796959,15110,25370$\\\bottomrule
\end{tabular}
\end{center}
For each graph the flip recursion of \cite[Theorem 1.4]{Flip} gives the displayed degree. The arithmetic certificates use $X_{e_0}=1,Y_{e_0}=a_{e_0}$, tail zero. Scale all free coordinates by $H=10^{86}$ and multiply each quadratic error by $H^2$. At an integer centre $z$, write $F$ for this scaled system and $J$ for its derivative. With $R=10^{52}$ each box satisfies
\[
      \|J(z)^{-1}F(z)\|_\infty+8R^2\|J(z)^{-1}\|_\infty<R .
\]
Indeed the largest left side divided by $R$ is below $10^{-12}$. On the box the derivative changes by at most $8R$ in row sum norm, so $w\mapsto w-J(z)^{-1}F(w)$ is a contraction into the box. The boxes are disjoint. Lemma~\ref{saturation} gives exhaustiveness.

\begin{figure}[ht]
\centering\includegraphics[width=.89\linewidth]{prism.pdf}
\caption{All $24$ real prism placements, balanced separately by boosts. Space is horizontal, time vertical. The two triangles and the matching edges use the first row of intervals.}
\end{figure}

\newpage The graph with edges $01,05,06,07,12,13,14,25,27,35,36,46,47$ has pinned degree $90$ by the same recursion. Its full congruence count $45$ is odd. The parity argument of Jackson and Owen \cite[Section 10]{JO} excludes total reality for generic Euclidean data. Indeed removing one edge leaves a connected graph, and with a different edge pinned the generic real fibre of the remaining measurements is a compact smooth one-manifold if nonempty. Compactness follows from the path bounds, and smoothness follows from independence and generic regularity. Reflection acts freely since a collinear configuration could provide at most seven independent measurements. The quotient is a union of circles, on which the deleted squared length takes a regular value an even number of times. Thus at most $44$ Euclidean classes occur. Odd realisation numbers are studied in \cite{Odd}. Theorem~\ref{main} gives all $45$ classes for every causal choice in the split form.

\section{A question}
\begin{question}
Which sign assignments on a Laman graph have universal reality in Proposition~\ref{signs}? Is there a combinatorial characterisation in terms of the signed graph alone?
\end{question}
The attachment argument allows loss of solutions at infinity. Requiring constant cardinality imposes a further condition even in that family.

\end{document}